\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\setlist[enumerate]{leftmargin=2.6em,topsep=3pt,itemsep=2pt}
\setlist[itemize]{leftmargin=2em,topsep=3pt,itemsep=2pt}

\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\ADC}{\mathsf{ADC}}
\newcommand{\ACC}{\mathsf{ACC}}
\newcommand{\BPI}{\mathsf{BPI}}
\newcommand{\SPOT}{\mathsf{SPOT}}
\newcommand{\SPOTS}{\mathsf{SPOTS}}
\newcommand{\SCOT}{\mathsf{SCOT}}
\newcommand{\SCOTS}{\mathsf{SCOTS}}
\newcommand{\axO}{\textup{(O)}}
\newcommand{\axSP}{\textup{(SP)}}
\newcommand{\axSN}{\textup{(SN)}}
\newcommand{\axSF}{\textup{(SF)}}
\newcommand{\axSC}{\textup{(SC)}}
\newcommand{\axIS}{\textup{(IS)}}
\newcommand{\axGT}{\textup{(GT)}}
\newcommand{\axHO}{\textup{(HO)}}
\newcommand{\axT}{\textup{(T)}}
\newcommand{\lev}[1]{\mathbb{S}_{#1}}         
\newcommand{\iso}[2]{\mathbf{I}_{#1}^{#2}}    
\newcommand{\la}{\mathsf{a}}
\newcommand{\lb}{\mathsf{b}}
\newcommand{\shift}[2]{#1^{\uparrow #2}}
\newcommand{\res}{\mathbin{\restriction}}
\newcommand{\cl}[1]{[#1]}                     
\newcommand{\Fn}{\operatorname{Fn}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\dR}{\dot{R}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\Ch}{\mathrm{Ch}}
\newcommand{\ind}{\mathbf{1}}                 
\newcommand{\forces}{\Vdash}

\title{The nonstandard set theory SPOTS is not conservative over ZF}
\author{Joshua Crisafi}
\thanks{\emph{Version of 29 December 2026.} The statements, proofs and text of this paper were
  produced with Claude, an AI system made by Anthropic. The proofs were refereed only by
  Claude; no human has checked them. See Section~\ref{ss:status}.}
\date{December 2026}
\hypersetup{pdftitle={The nonstandard set theory SPOTS is not conservative over ZF},
  pdfauthor={Joshua Crisafi}}

\begin{document}

\begin{abstract}
$\SPOTS$ is an axiomatic theory of nonstandard analysis with many levels of standardness, built
over $\ZF$ without the axiom of choice. Hrbacek conjectured that it is a conservative extension of
$\ZF$. We show that it is not, if $\ZF$ is consistent. We give a sentence $\varphi$ in the language
of membership, a weak choice principle for certain countable families of sets of reals, and prove
$\varphi$ in $\SPOTS$. Then we construct a symmetric extension of a model of $\ZFC$ in which $\ZF$
holds and $\varphi$ fails. The same sentence is provable in the theory $\SPOT+\mathrm{SC}$, which has
only one level of standardness, so this theory is not conservative over $\ZF$ either; this answers
a question of Hrbacek and Katz. Every transitive model of $\ZF$ that contains our model and has a
nonprincipal ultrafilter on the natural numbers also has a new real number. The proofs were produced and
checked by an AI system; no human mathematician has verified them.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The result}
Model-theoretic nonstandard analysis uses nonprincipal ultrafilters on the set of natural numbers,
whose existence is not provable in $\ZF$. Hrbacek and Katz \cite{HrbacekKatz21} showed that much of
the method does not need them: they introduced an axiomatic theory $\SPOT$, in the language of
set theory with an additional predicate ``$x$ is standard'', and proved that $\SPOT$ is a
conservative extension of $\ZF$. That is, every sentence in the language of membership that
$\SPOT$ proves is already a theorem of $\ZF$. Hrbacek \cite{Hrbacek24} extended $\SPOT$ to a theory
$\SPOTS$ with many levels of standardness, in which Jin's nonstandard proof of
Szemer\'edi's theorem can be carried out. He writes in the introduction of \cite{Hrbacek24}:
\begin{quote}
  ``It is an open problem whether $\SPOTS$ is a conservative extension of $\ZF$.''
\end{quote}
and in Section~4:
\begin{quote}
  ``Conjecture. $\SPOTS$ is a conservative extension of $\ZF$.''
\end{quote}

\begin{theorem}\label{thm:main}
Assume that $\ZF$ is consistent. There is a sentence $\varphi$ in the language of membership that is
provable in $\SPOTS$ and in $\SPOT+\mathrm{SC}$, but not in $\ZF$. Hence neither $\SPOTS$ nor
$\SPOT+\mathrm{SC}$ is a conservative extension of $\ZF$.
\end{theorem}

Here \axSC{} is the axiom schema of countable standardization, for formulas with arbitrary
parameters; see Section~\ref{ss:SC}. Whether $\SPOT+\mathrm{SC}$ is conservative over $\ZF$ is one of
the open problems listed in \cite[Section~8]{HrbacekKatz21}. The same question for the stronger theory
$\SPOT^++\mathrm{SC}$ is called open in \cite[footnote~4]{Hrbacek24}; the answer is negative for this
theory, too, since it proves $\varphi$ as well.

\subsection{The idea}
Let $\nu$ be a nonstandard natural number. For every standard set $x\subseteq\omega$, exactly one of
$x$ and $\omega\setminus x$ has $\nu$ as an element. So $\nu$ makes a choice between $x$ and
$\omega\setminus x$, and this choice does not change when $x$ is changed on a standard finite set. In
other words, on the standard sets $\nu$ acts like a nonprincipal ultrafilter. This ultrafilter is
an external object, and in $\SPOT$ it does not follow that a \emph{set} can be defined from it. In
$\SPOTS$, however, the homogeneity axiom \axHO{} moves $\nu$ to a higher level, and the standard part
axiom \axSP{} then brings back a standard set of natural numbers. Now suppose that for each $n<\omega$ a
function $Y_n$ is given that assigns a real to every sequence of choices of a certain kind. Then
the standard set can be made to code, for each $n$, the value of $Y_n$ at the sequence of choices made
by~$\nu$. The sentence $\varphi$ says only that some sequence of values, one for each $Y_n$, exists. In
$\ZF$ alone this can fail.

\subsection{Relation to known results}\label{ss:known}
The theorem agrees with the positive results that are known.
\begin{enumerate}[label=(\arabic*)]
\item The one-level theory $\SPOT^+=\SPOT+\axSN+\axSF$ is conservative over $\ZF$; see
  \cite[Sections~2 and~7]{Hrbacek24} and, for $\SPOT+\axSN$, \cite[Theorem~B]{HrbacekKatz21}. Here \axSN{} is standardization for formulas
  with standard parameters only, and \axSF{} is standardization over standard finite sets. Our proof
  of $\varphi$ standardizes a set that is defined from the nonstandard $\nu$ over an infinite set.
\item The theories $\SCOT$ and $\SCOTS$, which contain a schema of dependent choice, are conservative
  over $\ZF+\ADC$, where $\ADC$ is the axiom of dependent choice
  \cite{HrbacekKatz21,Hrbacek24}. In $\ZF+\ADC$ the sentence $\varphi$ is provable
  (Lemma~\ref{lem:phi-easy}).
\item Hrbacek \cite{Hrbacek12} proved that the one-level theories $\mathsf{IST}$, $\mathsf{BST}$ and
  $\mathsf{HST}$ without the axiom of choice are conservative over $\ZF+\BPI$, where $\BPI$ is the
  Boolean prime ideal theorem, and he writes that the same is likely for the theories
  $\mathsf{RIST}$ and $\mathsf{GRIST}$ with many levels of standardness. Again $\varphi$ is provable in $\ZF+\BPI$ (Lemma~\ref{lem:phi-easy}).
\end{enumerate}
The first arXiv version of \cite{Hrbacek24} also states that $\SPOTS$ is conservative over
$\ZF+\ACC$, where $\ACC$ is the axiom of countable choice; a note in the second version says that this
claim is unproved. As $\varphi$ is provable in $\ZF+\ACC$, our theorem does not decide that question.

The method of the second half is classical. Automorphisms that replace a Cohen real by its complement
modulo a finite set are the standard way to show that Feferman's model of $\ZF$ \cite{Feferman65} has no
nonprincipal ultrafilter on~$\omega$; see also Blass \cite{Blass77}. What we need in addition is a
model in which functions defined on all \emph{infinite} sequences of such choices are present, but
no sequence of values of these functions.

A search of the literature, of arXiv and of public code repositories in December 2026 found no
earlier answer to either question. The search was made by an AI system and may be incomplete.

\subsection{How this paper was produced, and its status}\label{ss:status}
The statements, the proofs and the text were produced by Claude, an AI system made by Anthropic, at the
request of the author named on the title page. The author directed the project and did not derive or
check the proofs. The proof that $\SPOTS$ and $\SPOT+\mathrm{SC}$ prove $\varphi$, the model of $\ZF$
in Sections~\ref{sec:forcing}--\ref{sec:values} and the text of this paper were made with the model
Claude Opus~5.6. The proof was then checked in three separate
runs that were given only a written text and the list of axioms. One run with the model Claude Fable~5.2
and one with Claude Opus~5.6 read an earlier write-up of the proof; Theorem~\ref{thm:SC} was seen only by the
second of them. A further run with Claude Fable~5.2 read this paper, including Corollary~\ref{cor:uf}. All
three reported that the proofs are correct. The last one asked for some changes of wording, among them a
correction of a remark on Corollary~\ref{cor:uf} that claimed too much; they were made afterwards and were
not checked by a further run. So the checks were made by the same AI system that had found the proof, and one
of them by the same model. The quotations and references were compared with the arXiv versions of
\cite{Hrbacek24,HrbacekKatz21} by Claude, not by a human. No human
mathematician has verified the proof, and it has not been formalized in a proof assistant. The reader
should treat the result accordingly. Corrections are welcome.

\section{The sentence}\label{sec:phi}

We identify $2^\omega$ with the power set of $\omega$ and call its elements reals. We write $+$ for
addition modulo $2$ on $2=\{0,1\}$ and, coordinatewise, on $2^\omega$. For $z\in2^\omega$ let
$z+0=z$ and $z+1=\omega\setminus z$, and let $\cl z$ be the set of all $z'\subseteq\omega$ that differ
from $z$ in finitely many places. Then $\cl z\ne\cl{z+1}$. For $x=\langle x^i:i<\omega\rangle\in
(2^\omega)^\omega$ and $c\in2^\omega$ let
\[
  u(x,c)=\bigl\langle\, \cl{x^i+c(i)} : i<\omega \,\bigr\rangle .
\]
So $u(x,c)$ chooses, for each $i$, one of the two classes $\cl{x^i}$ and $\cl{\omega\setminus x^i}$,
according to the digit $c(i)$. When $x$ is given, $u(x,c)$ determines $c$.

\begin{definition}\label{def:phi}
A \emph{binary family} is a sequence $\langle Y_n:n<\omega\rangle$ of functions such that for
each $n$ there is $x\in(2^\omega)^\omega$ with
$\dom(Y_n)=\{u(x,c):c\in2^\omega\}$, and $\ran(Y_n)\subseteq2^\omega$. The sentence $\varphi$ is:
\begin{quote}
  for every binary family $\langle Y_n:n<\omega\rangle$ there is a sequence
  $\langle z(n):n<\omega\rangle$ with $z(n)\in\ran(Y_n)$ for all $n<\omega$.
\end{quote}
\end{definition}

No sequence $\langle x_n:n<\omega\rangle$ of witnesses $x$ is assumed to be given with the family.

\begin{lemma}[$\ZF$]\label{lem:phi-easy}
Each of the following implies $\varphi$: countable choice for sets of reals; the existence of a
nonprincipal ultrafilter on $\omega$. In particular $\varphi$ is a theorem of $\ZF+\ACC$, of $\ZF+\ADC$
and of $\ZF+\BPI$.
\end{lemma}

\begin{proof}
The first claim is clear, since the sets $\ran(Y_n)$ are nonempty. For the second, let $U$ be a
nonprincipal ultrafilter on $\omega$. It is closed under finite modifications. So for each
$x\subseteq\omega$ exactly one of the classes $\cl x$, $\cl{\omega\setminus x}$ is a subset of $U$.
Hence for each $n$ there is exactly one $u_n\in\dom(Y_n)$ with $u_n(i)\subseteq U$ for all $i<\omega$.
This description of $u_n$ does not mention a witness $x$, so the sequence
$\langle u_n:n<\omega\rangle$ exists, and we can put $z(n)=Y_n(u_n)$.
\end{proof}

\section{The sentence is provable in SPOTS}\label{sec:spots}

\subsection{The axioms}
We recall from \cite[Sections~2 and~4]{Hrbacek24} what we use. \emph{Labels} $\la,\lb$ are standard
finite subsets of $\omega$. For each label there is a class $\lev\la$, the level with label $\la$.
The class $\lev0=\lev\emptyset$ is the class of standard sets, and for a standard natural number
$n=\{0,\dots,n-1\}$ the level $\lev n$ is the one with label $n$; so $\lev1=\lev{\{0\}}$. If
$|\la|=|\lb|$, there is a map $\iso\la\lb$ from $\lev\la$ onto $\lev\lb$. The theory $\SPOTS$ has the
axioms of $\ZF$, with separation and replacement for formulas in the language of membership only, and
the following axioms.
\begin{itemize}
\item[\axO] There is $\nu\in\omega\cap\lev1$ that differs from every standard natural number.
\item[\axSP] For every $A\subseteq\omega$ there is a standard $B\subseteq\omega$ with the same standard
  elements as $A$.
\item[\axSN] For every formula $\Phi(v)$ with standard parameters and every standard $A$ there is
  a standard $S$ such that for all standard $x$: $x\in S$ if and only if $x\in A$ and $\Phi(x)$.
\item[\axSF] The same as \axSN{} with arbitrary parameters in $\Phi$, for standard finite sets $A$.
\item[\axIS] Structural axioms. Among them: every set lies in some level; $\lev{\la\cap\lb}
  =\lev\la\cap\lev\lb$, so that $\lev\la\subseteq\lev\lb$ if $\la\subseteq\lb$; the maps $\iso\la\lb$
  are isomorphisms for $\in$, are closed under inverses and compositions, and $\iso\la\la$ is the
  identity; if $\la'\subseteq\la$ and $\lb'$ is the image of $\la'$ under the increasing bijection
  from $\la$ to $\lb$, then $\iso\la\lb$ extends $\iso{\la'}{\lb'}$.
\item[\axGT] Generalized transfer: each $\lev\la$ is an elementary submodel of the universe, for
  formulas in the language of membership.
\item[\axHO] Homogeneous shift. Let $r$ be a standard natural number, $r\oplus\la=\{r+s:s\in\la\}$ and
  $r\boxplus\la=r\cup(r\oplus\la)$. A formula is \emph{admissible} if all its quantifiers are of the
  form $\forall v\in\lev\la$ or $\exists v\in\lev\la$ and labels occur only as indices of $\lev{}$ and
  $\mathbf I$. Let $\shift\Phi r$ be the formula $\Phi$ with every $\lev\la$ replaced by
  $\lev{r\boxplus\la}$ and every $\iso\la\lb$ by $\iso{r\boxplus\la}{r\boxplus\lb}$. Then for each
  admissible $\Phi$, each label $\la$ and all $x_1,\dots,x_k\in\lev\la$,
  \[
    \Phi(x_1,\dots,x_k)\iff
    \shift\Phi r\bigl(\iso\la{r\oplus\la}(x_1),\dots,\iso\la{r\oplus\la}(x_k)\bigr).
  \]
\end{itemize}
We shall not use \axSN. A set defined by a formula in the language of membership from parameters in
$\lev\la$ belongs to $\lev\la$, by \axGT; in particular $\omega$ is standard.

\subsection{The proof}
\begin{theorem}\label{thm:spots}
$\SPOTS$ proves $\varphi$.
\end{theorem}

\begin{proof}
By \axGT{} it is enough to consider a standard binary family $Y=\langle Y_n:n<\omega\rangle$ and to
find a standard sequence $z$ as required. Let $\nu$ be as in \axO.

\emph{Step 0: $\nu$ exceeds every standard natural number.} Suppose that $\nu<n$ for a standard
$n$. By \axSP{} there is a standard $B\subseteq\omega$ with the same standard elements as
$\{m:m<\nu\}$. By \axGT, $B$ is an initial segment of $\omega$ and $B\subseteq n$. So $B$ is a standard
natural number $m_0$. If $m_0>0$ then $m_0-1$ is a standard element of $B$, so $m_0-1<\nu$;
hence $m_0\le\nu$ in all cases. And $m_0\notin B$, so $\nu\le m_0$. Thus $\nu=m_0$ is standard, a
contradiction.

\emph{Step 1: the choices made by $\nu$.} Call a standard set $x\subseteq\omega$ \emph{large} if
$\nu\in x$. Exactly one of $x$ and $\omega\setminus x$ is large. If $x$ and $x'$ are standard and differ
by a finite set, then this finite set is standard, so it is bounded by a standard number and does not
contain $\nu$; hence $x$ is large if and only if $x'$ is. So for each standard $x$, exactly one of
the two classes $\cl x$, $\cl{\omega\setminus x}$ has the property that all its standard elements are
large. We call this class large, too.

Fix a standard $n$. By \axGT{} there is a standard $x=\langle x^i:i<\omega\rangle$ with
$\dom(Y_n)=\{u(x,c):c\in2^\omega\}$. The set $\{i<\omega:\nu\notin x^i\}$ exists by separation for
formulas in the language of membership. By \axSP{} there is a standard $c$ with the same standard
elements. So for standard $i$ we have $c(i)=0$ if and only if $x^i$ is large, and $u(x,c)$ is a
standard element $u$ of $\dom(Y_n)$ such that $u(i)$ is large for every standard $i$. It is the only
one: by \axGT{} every standard element of $\dom(Y_n)$ is $u(x,c')$ with a standard $c'$, and if
$c'\ne c$, then $c'(i)\neq c(i)$ for some standard $i$, so that $u(x,c')(i)$ is not large. This
description of $u$ does not mention $x$. We denote $u$ by $u_n$.

\emph{Step 2: the formula.} Let $\Phi(k,\nu,Y,\omega)$ be the formula
\begin{multline*}
 \exists n,m\in\omega\cap\lev0\ \exists u\in\lev0\,\bigl[\,k=2^n3^m\ \wedge\ u\in\dom(Y_n)\ \wedge\
 Y_n(u)(m)=1\\
 \wedge\ \forall i\in\omega\cap\lev0\ \forall v\in\lev0\,(v\in u(i)\to\nu\in v)\,\bigr],
\end{multline*}
where the parts $k=2^n3^m$, $u\in\dom(Y_n)$, $Y_n(u)(m)=1$ and $v\in u(i)$ stand for formulas in the
language of membership \emph{relativized to $\lev0$}: all their quantifiers are restricted to $\lev0$. So
$\Phi$ is an admissible formula; $\omega$ is a parameter in it, not a label. For $k\in\lev0$ these parts
speak about elements of $\lev0$ only, so by \axGT{} the relativization does not change their meaning. By
Step~1 we have for all standard $n$ and $m$
\begin{equation}\label{eq:Phi}
  \Phi(2^n3^m,\nu,Y,\omega)\iff Y_n(u_n)(m)=1 .
\end{equation}

\emph{Step 3: a standard set.} We claim that there is a standard $B\subseteq\omega$ such that
\begin{equation}\label{eq:B}
  k\in B\iff\Phi(k,\nu,Y,\omega)\qquad\text{for all standard }k\in\omega .
\end{equation}
By \axSF, applied to the standard finite sets $j\in\omega\cap\lev0$, we have
\[
  \forall j\in\omega\cap\lev0\ \exists s\in\lev0\ \forall k\in\omega\cap\lev0\
  \bigl(k<j\to(k\in s\leftrightarrow\Phi(k,\nu,Y,\omega))\bigr).
\]
This is an admissible formula, and its parameters $\nu$, $Y$ and $\omega$ are in $\lev1=\lev{\{0\}}$.
We apply \axHO{} with $r=1$ and $\la=\{0\}$; then $r\oplus\la=\{1\}$. By \axIS{} the map
$\iso{\{0\}}{\{1\}}$ extends $\iso\emptyset\emptyset$, which is the identity on $\lev0$; so it does not
move $Y$, $\omega$ or any standard number. Let $\nu'=\iso{\{0\}}{\{1\}}(\nu)$. As
$1\boxplus\emptyset=\{0\}$, the level $\lev0$ is replaced by $\lev1$. So
\[
  \forall j\in\omega\cap\lev1\ \exists s\in\lev1\ \forall k\in\omega\cap\lev1\
  \bigl(k<j\to(k\in s\leftrightarrow\shift\Phi1(k,\nu',Y,\omega))\bigr).
\]
Now $\nu$ itself is an element of $\omega\cap\lev1$, and we can take $j=\nu$. By Step~0 every standard
$k$ is below $\nu$, and it lies in $\lev1$. We obtain $s\in\lev1$ such that
$k\in s\leftrightarrow\shift\Phi1(k,\nu',Y,\omega)$ for all standard $k$. By \axHO{} again, now for the
formula $\Phi$ and the parameters $k,\nu,Y,\omega$, we have $\shift\Phi1(k,\nu',Y,\omega)\leftrightarrow\Phi(k,\nu,Y,\omega)$
for standard $k$. Finally \axSP, applied to $s\cap\omega$, gives a standard $B\subseteq\omega$ with
the same standard elements as $s\cap\omega$. This is \eqref{eq:B}.

\emph{Step 4: conclusion.} For $n<\omega$ let $z(n)=\{m<\omega:2^n3^m\in B\}$. The sequence $z$ is
standard. For standard $n$, \eqref{eq:B} and \eqref{eq:Phi} show that the standard sets $z(n)$ and
$Y_n(u_n)$ have the same standard elements. By \axGT{} they are equal, so $z(n)\in\ran(Y_n)$. By \axGT{}
again, $z(n)\in\ran(Y_n)$ for all $n<\omega$.
\end{proof}

\subsection{One level of standardness and countable standardization}\label{ss:SC}
The theory $\SPOT$ of \cite{HrbacekKatz21} has a predicate for ``standard'' in place of the levels.
Its axioms are those of $\ZF$ (with separation and replacement for formulas in the language of
membership), the transfer axiom \axT{}, which says that the class of standard sets is an elementary
submodel of the universe for formulas in the language of membership, the axiom \axSP, and the
axiom \axO{} in the form: there is a nonstandard natural number. Countable standardization is the
following schema, for all formulas $\psi$ in the language of $\SPOT$ with \emph{arbitrary} parameters.
\begin{itemize}
\item[\axSC] There is a standard $S\subseteq\omega$ such that for all standard $k\in\omega$:
  $k\in S$ if and only if $\psi(k)$.
\end{itemize}

\begin{theorem}\label{thm:SC}
$\SPOT+\mathrm{SC}$ proves $\varphi$.
\end{theorem}

\begin{proof}
Steps 0, 1, 2 and 4 of the proof of Theorem~\ref{thm:spots} use only \axO, \axSP{} and transfer, if
$\lev0$ is read as the class of standard sets. Step~3 is needed only to find a standard set $B$ with
\eqref{eq:B}, and \axSC, applied to the formula $\Phi(k,\nu,Y,\omega)$ with the parameters $\nu$, $Y$ and $\omega$,
gives such a set at once.
\end{proof}

\section{The forcing}\label{sec:forcing}

The rest of the paper constructs a model of $\ZF$ in which $\varphi$ fails. Background on symmetric
extensions and iterated forcing can be found in \cite[Chapters~14--16]{Jech03} and \cite{Jech73}. If
$\pi$ is an automorphism of a forcing $\PP$, then $\pi$ acts on $\PP$-names, and
$(\pi\sigma)^G=\sigma^{\pi^{-1}[G]}$ for generic $G$. For a set $I$ let $\Fn(I,2)$ be the set of finite
partial functions from $I$ to $2$, ordered by reverse inclusion. For a finite set $d\subseteq\omega$ let
$\ind_d\in2^\omega$ be its characteristic function.

Let $W$ be a countable transitive model of $\ZFC$; at the end of Section~\ref{sec:values} we say why
this assumption is harmless. In $W$ we define a finite-support iteration
$\langle\PP_\beta,\dR_\beta\rangle$ of length $\omega_1=\omega_1^W$, with limit $\PP=\PP_{\omega_1}$:
\begin{itemize}
\item $R_0=\Fn(\omega\times\omega\times\omega,2)$;
\item for $1\le\beta<\omega_1$, $\dR_\beta$ is a name for $R_\beta=\Fn(\omega\times\cC_\beta\times
  \omega,2)$, computed in $W[G_\beta]$, where
  \[ \cC_\beta=(2^\omega\cap W[G_\beta])\setminus\bigcup_{1\le\gamma<\beta}W[G_\gamma] . \]
\end{itemize}
A condition in $\PP_\alpha$ is a function $p$ with finite domain $\dom p\subset\alpha$ such that
$p(\beta)$ is a $\PP_\beta$-name with $\forces p(\beta)\in\dR_\beta$ for $\beta\in\dom p$; names that the
trivial condition forces to be equal are identified, and we fix a set of representatives. The order is: $p\le q$ if $\dom q\subseteq\dom p$ and
$p\res\beta\forces p(\beta)\supseteq q(\beta)$ for all $\beta\in\dom q$. So
$\PP_\beta\subseteq\PP_\alpha$ for $\beta<\alpha$. As $\PP_0$ is trivial, we treat $p(0)$ as an
element of $R_0$. Let $G$ be $\PP$-generic over $W$, and
$G_\beta=G\cap\PP_\beta$.

All $R_\beta$ satisfy the countable chain condition, so $\PP$ does. Hence every real of $W[G]$ lies in
$W[G_\beta]$ for some $\beta<\omega_1$, and so there is exactly one $\beta$ with $1\le\beta<\omega_1$ and
$c\in\cC_\beta$. Let $g_\beta$ be the generic function given by $G$ at stage $\beta$. Define
\begin{itemize}
\item $x_n^i(m)=g_0(n,i,m)$ and $x_n=\langle x_n^i:i<\omega\rangle$, for $n,i,m<\omega$;
\item $y_{n,c}(m)=g_\beta(n,c,m)$ for $n,m<\omega$ and $c\in\cC_\beta$.
\end{itemize}
So the real $y_{n,c}$ is defined for all $n<\omega$ and all $c\in2^\omega\cap W[G]$.

\begin{lemma}\label{lem:D}
For fixed $n$, the reals $y_{n,c}$ $(c\in2^\omega\cap W[G])$ are pairwise distinct.
\end{lemma}
\begin{proof}
Let $c\ne c'$. If both are in $\cC_\beta$, then $y_{n,c}\ne y_{n,c'}$ by genericity of $g_\beta$.
If $c\in\cC_\beta$ and $c'\in\cC_{\beta'}$ with $\beta<\beta'$, then
$y_{n,c}\in W[G_{\beta+1}]\subseteq W[G_{\beta'}]$, but $y_{n,c'}$ is Cohen generic over $W[G_{\beta'}]$.
\end{proof}

In $W[G]$ let
\[
  \Ch_n=\{u(x_n,c):c\in2^\omega\},\qquad Y_n(u(x_n,c))=y_{n,c},\qquad \cD=\langle Y_n:n<\omega\rangle .
\]
$Y_n$ is a function on $\Ch_n$, since $u(x_n,c)$ determines $c$. We write $x_n(G)$, $Y_n(G)$, $\cD(G)$
and so on when the dependence on $G$ matters.

\section{Automorphisms}\label{sec:aut}

Let $\tau=(k,d,m_0)$ with $k,m_0<\omega$ and $d\subset\omega$ finite. For $\beta\ge1$ let $T=T^\tau$ be the
map on $R_\beta$ that moves the entry of a condition at $(n,c,m)$ to $(n,c,m)$ if $n\ne k$, and to
$(k,c+\ind_d,m)$ if $n=k$. As $\ind_d\in W$, the map $c\mapsto c+\ind_d$ permutes $\cC_\beta$, so $T$ is an
automorphism of $R_\beta$. Define $\pi=\pi^\tau$ on $\PP_\alpha$ by recursion on $\alpha\le\omega_1$:
$\dom\pi(p)=\dom p$ and
\begin{itemize}
\item $\pi(p)(0)$ is $p(0)$ with the values at all places $(k,i,m)$ with $i\in d$ and $m\ge m_0$ changed;
\item $\pi(p)(\beta)=T(\pi_\beta(p(\beta)))$ for $\beta\ge1$, where $\pi_\beta=\pi\res\PP_\beta$ acts on
  $\PP_\beta$-names.
\end{itemize}
Here $\pi(p)(\beta)$ denotes the chosen representative of the name on the right. This is well defined,
since $\pi_\beta$ and $T$ preserve forced equality of names.

\begin{lemma}\label{lem:aut}
Each $\pi^\tau$ is a well-defined automorphism of $\PP$, and $\pi^\tau[\PP_\beta]=\PP_\beta$ for all
$\beta$. Any two of these automorphisms commute.
\end{lemma}
\begin{proof}
Assume the first claim for $\PP_\beta$, and let $H$ be $\PP_\beta$-generic. For $\gamma\le\beta$ we
have $\pi_\beta[H]\cap\PP_\gamma=\pi_\gamma[H\cap\PP_\gamma]$, and $\pi_\gamma\in W$, so $H\cap\PP_\gamma$
and $\pi_\gamma[H\cap\PP_\gamma]$ generate the same model. Therefore $\cC_\beta$, $R_\beta$ and $T$ are the
same whether they are computed from $H$, from $\pi_\beta[H]$ or from $\pi_\beta^{-1}[H]$. So
$\forces\pi_\beta(\dR_\beta)=\dR_\beta$, and $\pi(p)(\beta)$ is again a name for an element of
$R_\beta$. If $p\res\beta\forces p(\beta)\supseteq q(\beta)$, then
$\pi_\beta(p\res\beta)\forces\pi_\beta(p(\beta))\supseteq\pi_\beta(q(\beta))$, and $T$ preserves
$\supseteq$. The inverse of $\pi$ at $\beta$ is $p'\mapsto\pi_\beta^{-1}(T^{-1}(p'(\beta)))$. This proves
the first claim by induction; at limit stages nothing is to be shown, since the supports are finite. The maps $T^\tau$ and $T^{\tau'}$ commute, and $T^{\tau'}$ is defined in
$W[G_\beta]$ from $\cC_\beta$ and parameters in $W$, so its name is forced to be fixed by $\pi^\tau_\beta$.
With this the second claim follows by induction, too.
\end{proof}

Let $G'=\pi^\tau[G]$. As $(\pi_\beta\sigma)^{\pi_\beta[G_\beta]}=\sigma^{G_\beta}$, we have
$g_\beta(G')=T(g_\beta(G))$ for $\beta\ge1$, and $T$ is its own inverse. Hence, with $\tau=(k,d,m_0)$:
\begin{enumerate}[label=\textup{(E\arabic*)}]
\item\label{E1} $x_n^i(G')=x_n^i(G)$ unless $n=k$ and $i\in d$; in this case $x_k^i(G')$ differs from
  $\omega\setminus x_k^i(G)$ only below $m_0$.
\item\label{E2} $y_{n,c}(G')=y_{n,c}(G)$ for $n\ne k$, and $y_{k,c}(G')=y_{k,c+\ind_d}(G)$.
\item\label{E3} $\cD(G')=\cD(G)$.
\end{enumerate}
To see \ref{E3} for $n=k$, note that $u(x_k(G'),c)=u(x_k(G),c+\ind_d)$ by \ref{E1}. So
$\Ch_k(G')=\Ch_k(G)$, and $Y_k(G')$ maps this element to
$y_{k,c}(G')=y_{k,c+\ind_d}(G)$, as $Y_k(G)$ does.

\section{The model}\label{sec:model}

Let $\cG$ be the group generated by all $\pi^\tau$. It is abelian. For $k<\omega$ let $\cH_k$ be the
subgroup generated by the $\pi^{(k',d,m_0)}$ with $k'\ge k$. Let $\cF$ be the set of all subgroups of
$\cG$ that contain some $\cH_k$. This is a filter of subgroups, and it is normal, since $\cG$ is
abelian. Let $\HS$ be the class of hereditarily symmetric names with respect to $\cF$, and let
\[
  M=M(G)=\{\sigma^G:\sigma\in\HS\}.
\]
Then $M$ is a transitive model of $\ZF$ and $W\subseteq M\subseteq W[G]$; see
\cite[Chapter~15]{Jech03}. For $\pi\in\cG$ we have $\pi[\HS]=\HS$, and therefore $M(\pi[G])=M(G)$.

\begin{lemma}\label{lem:rec}
Let $\dot X\in W$ be a $\PP$-name with $\dot X^G\subseteq M$, and let $k<\omega$ be such that
$\forces\pi\dot X=\dot X$ for all $\pi\in\cH_k$. Then $\dot X^G\in M$.
\end{lemma}
\begin{proof}
By replacement in $W$ there is an ordinal $\lambda$ such that the set of names in $V_\lambda^W$ is mapped
onto itself by every $\pi\in\cG$, and such that for all names $\sigma'\in\dom\dot X$ and all $p\in\PP$: if
there is $\sigma\in\HS$ with $p\forces\sigma'=\sigma$, then there is such a $\sigma$ in $V_\lambda$. Let
\[
  \dot X'=\{(\sigma,p):\sigma\in\HS\cap V_\lambda,\ p\forces\sigma\in\dot X\}.
\]
Clearly $\dot X'^G\subseteq\dot X^G$. Conversely let $b\in\dot X^G$, say $b=\sigma'^G$ with
$\sigma'\in\dom\dot X$. As $b\in M$, some $p\in G$ forces $\sigma'=\sigma$ for some $\sigma\in\HS$, and we
can take $\sigma\in V_\lambda$. Some $p'\in G$ forces $\sigma\in\dot X$. So $b=\sigma^G\in\dot X'^G$.
Hence $\dot X'^G=\dot X^G$. For $\pi\in\cH_k$ we have
\[
  p\forces\sigma\in\dot X\iff\pi p\forces\pi\sigma\in\pi\dot X\iff\pi p\forces\pi\sigma\in\dot X .
\]
So $\pi\dot X'=\dot X'$, and $\dot X'\in\HS$.
\end{proof}

\begin{lemma}\label{lem:inM}
Let $n<\omega$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $x_n\in M$.
\item If $c\in2^\omega\cap M$, then $u(x_n,c)\in M$. If $u\in\Ch_n\cap M$, then $u=u(x_n,c)$ with
  $c\in M$.
\item If $u\in\Ch_n\cap M$, then $Y_n(u)\in M$.
\item The sequence $\cD_M=\langle Y_n\res M:n<\omega\rangle$ is in $M$, where
  $Y_n\res M=Y_n\res(\Ch_n\cap M)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By \ref{E1}, $x_n(\pi[H])=x_n(H)$ for all generic $H$ and all $\pi\in\cH_{n+1}$. So the canonical
name of the set $\{(i,m):x_n^i(m)=1\}\subseteq\omega\times\omega$ is forced to be fixed by $\cH_{n+1}$. By
Lemma~\ref{lem:rec} this set is in $M$, and $x_n$ can be read off from it in $M$.

(2) $M$ contains all finite modifications of its reals, so the classes $\cl z$ for $z\in M$ are the same
in $M$ and in $W[G]$. This gives the first claim. If $u=u(x_n,c)\in M$, then $c(i)=0$ if and only if
$x_n^i\in u(i)$, so $c\in M$.

(3) Let $u=\dot u^G$, where $\dot u\in\HS$ is fixed by $\cH_l$. Let $\dot y$ be a name such that for
every generic $H$ we have $\dot y^H=Y_n(H)(\dot u^H)$ if $\dot u^H\in\Ch_n(H)$, and $\dot y^H=\emptyset$
otherwise. Let $\pi\in\cH_l$. Then $\dot u^{\pi^{-1}[H]}=(\pi\dot u)^H=\dot u^H$, and
$Y_n(\pi^{-1}[H])=Y_n(H)$ by \ref{E3}. So $(\pi\dot y)^H=\dot y^{\pi^{-1}[H]}=\dot y^H$ for all $H$, and
Lemma~\ref{lem:rec} gives $\dot y^G\in M$.

(4) For generic $H$ let $E(H)=\{(n,u,Y_n(H)(u)):n<\omega,\ u\in\Ch_n(H)\cap M(H)\}$. Every element of
$\Ch_n(H)$ is $u(x_n(H),\dot c^H)$ for a nice name $\dot c$ of a real, and these names form a set in
$W$. So, as in the proof of Lemma~\ref{lem:rec}, replacement in $W$ gives an ordinal $\lambda$ such that
for all $n$ and $H$ every element of $\Ch_n(H)\cap M(H)$ is $\sigma^H$ for some
$\sigma\in\HS\cap V_\lambda$. Hence $E(H)$ can be defined in $W[H]$ from $H$ and parameters in $W$,
in the same way for all $H$, and there is a name $\dot E$ with $\dot E^H=E(H)$ for all $H$. By (2) and
(3), $E(G)\subseteq M$. As $\cD(\pi^{-1}[H])=\cD(H)$ and $M(\pi^{-1}[H])=M(H)$ for all $\pi\in\cG$, we have
$\forces\pi\dot E=\dot E$ for all $\pi\in\cG$. By Lemma~\ref{lem:rec}, $E(G)\in M$.
\end{proof}

By Lemma~\ref{lem:inM}, in $M$ the sequence $\cD_M$ is a binary family: the domain of $Y_n\res M$ is
$\{u(x_n,c):c\in2^\omega\cap M\}$, and its values are reals of $M$.

\section{There is no sequence of values in the model}\label{sec:values}

\begin{lemma}\label{lem:compat}
For every $q\in\PP$ and $k<\omega$ there are $q^*\le q$, a finite set $d\subset\omega$ with $0\in d$, and
$m_0<\omega$ such that $q^*$ and $\pi^{(k,d,m_0)}(q^*)$ are compatible.
\end{lemma}
\begin{proof}
\emph{Construction of $q^*$.} Start with $q_0=q$. At step $j$ let $\beta_j$ be the largest nonzero element
of $\dom q_j$ that is smaller than $\beta_{j-1}$ (smaller than $\omega_1$ if $j=0$). If there is none, stop.
Otherwise extend $q_j\res\beta_j$ in $\PP_{\beta_j}$ to a condition $s_j$ in the following way.
\begin{enumerate}[label=(\roman*)]
\item First $s_j$ decides the size $r_j$ of $q_j(\beta_j)$, and there are integers $n_e,m_e,v_e$ and names
  $\dot c_e$ with $s_j\forces q_j(\beta_j)=\{((n_e,\dot c_e,m_e),v_e):e<r_j\}$.
\item For all $e,e'<r_j$, $s_j$ decides whether $\dot c_e=\dot c_{e'}$, and if they are different, it
  decides a place where they differ.
\item Choose $N_j\ge1$ larger than all places in (ii) and such that $r_j^2\,2^{-N_j}\le2^{-j-3}$. Then
  $s_j$ decides $\dot c_e\res N_j$ for all $e<r_j$, say $s_j\forces\dot c_e\res N_j=\sigma_e$.
\end{enumerate}
The objects $n_e,m_e,v_e,\dot c_e,\sigma_e$ depend on $j$, too. Let
$q_{j+1}=s_j\cup q_j\res[\beta_j,\omega_1)$. Later steps only strengthen the part below $\beta_j$. The
ordinals $\beta_j$ are strictly decreasing, so the construction stops after finitely many steps, say
after $J$ steps. Let $q^*=q_J$. Then $\dom q^*\subseteq\{0,\beta_0,\dots,\beta_{J-1}\}$ and
$q^*\res\beta_j\le s_j$ for $j<J$. By (ii) and (iii), for each $j<J$ and $e,e'<r_j$,
\begin{equation}\label{eq:dagger}
  \sigma_e=\sigma_{e'}\quad\text{implies}\quad q^*\res\beta_j\forces\dot c_e=\dot c_{e'} .
\end{equation}

\emph{Choice of $d$ and $m_0$.} Let $N\ge1$ be such that $N\ge N_j$ for all $j<J$. There are $2^{N-1}$
elements $\delta\in2^N$ with $\delta(0)=1$. For given $j$, at most
$r_j^2\,2^{N-N_j}\le2^{N-j-3}$ elements $\delta\in2^N$ satisfy $\delta\res N_j=\sigma_e+\sigma_{e'}$ for some
$e,e'<r_j$. The sum over $j$ is at most $2^{N-2}<2^{N-1}$. So there is $\delta\in2^N$ with $\delta(0)=1$ and
\begin{equation}\label{eq:ddagger}
  \delta\res N_j\ne\sigma_e+\sigma_{e'}\qquad\text{for all }j<J\text{ and }e,e'<r_j .
\end{equation}
Let $d=\{i<N:\delta(i)=1\}$. Let $m_0$ be larger than every $m$ that occurs in $\dom q^*(0)$ (if
$0\in\dom q^*$), and let $\pi=\pi^{(k,d,m_0)}$.

\emph{Compatibility.} We construct a common extension of $q^*$ and $\pi(q^*)$ from below, through
$\beta_{J-1}<\dots<\beta_0$. Below $\beta_{J-1}$ (below $\omega_1$, if $J=0$) the domain of $q^*$ is
contained in $\{0\}$, and $\pi(q^*)(0)=q^*(0)$ by the choice of $m_0$. Now let $t\in\PP_{\beta_j}$ be a
common extension of $q^*\res\beta_j$ and $\pi(q^*)\res\beta_j=\pi(q^*\res\beta_j)$. Then $t$ forces
\begin{align*}
  q^*(\beta_j)&=\{((n_e,\dot c_e,m_e),v_e):e<r_j\}, & \dot c_e\res N_j&=\sigma_e,\\
  \pi(q^*)(\beta_j)&=\{((n_e,\dot c'_e,m_e),v_e):e<r_j\}, & (\pi\dot c_e)\res N_j&=\sigma_e,
\end{align*}
where $\dot c'_e=\pi\dot c_e$ if $n_e\ne k$, and $\dot c'_e=\pi\dot c_e+\ind_d$ if $n_e=k$. We claim that $t$
forces the union of these two finite functions to be a function. Suppose that some extension of $t$ forces
$(n_e,\dot c_e,m_e)=(n_{e'},\dot c'_{e'},m_{e'})$. If $n_e=k$, then restriction to $N_j$ gives
$\sigma_e=\sigma_{e'}+\delta\res N_j$, which contradicts \eqref{eq:ddagger}. If $n_e\ne k$, then restriction
to $N_j$ gives $\sigma_e=\sigma_{e'}$. By \eqref{eq:dagger}, $t\forces\dot c_e=\dot c_{e'}$. So the entries
$e$ and $e'$ of the function $q^*(\beta_j)$ are at the same place, and $v_e=v_{e'}$. This proves the claim.
So $t$ together with a name at $\beta_j$ for this union (and for $\emptyset$, if the union is not a function)
is a common extension of $q^*\res(\beta_j+1)$ and
$\pi(q^*)\res(\beta_j+1)$. As $\dom q^*$ has no elements strictly between $\beta_j$ and $\beta_{j-1}$, the
construction can be continued.
\end{proof}

\begin{proposition}\label{prop:fail}
There is no $z\in M$ with $z(n)\in\ran(Y_n)$ for all $n<\omega$. Hence $\varphi$ fails in $M$.
\end{proposition}
\begin{proof}
Suppose that $z=\dot z^G$ is such a sequence, where $\dot z\in\HS$ is fixed by $\cH_k$. By
Lemma~\ref{lem:D} there is exactly one $c\in2^\omega\cap W[G]$ with $z(k)=y_{k,c}$. So there are $q\in G$ and
$v\in\{0,1\}$ such that $q$ forces: there is exactly one real $c$ with $\dot z(k)=y_{k,c}$, and $c(0)=v$.

Take $q^*\le q$, $d$ and $m_0$ from Lemma~\ref{lem:compat}, and let $\pi=\pi^{(k,d,m_0)}\in\cH_k$. Let $H$
be a generic filter that contains a common extension of $q^*$ and $\pi(q^*)$, and let $H'=\pi^{-1}[H]$. Then
$H'$ is generic, $W[H']=W[H]$, $q^*\in H\cap H'$ and $H=\pi[H']$. As $\pi\dot z=\dot z$, we have
$\dot z^{H'}=(\pi\dot z)^H=\dot z^H$. Let $c$ and $c'$ be the reals with
\[
  \dot z^H(k)=y_{k,c}(H)\qquad\text{and}\qquad\dot z^{H'}(k)=y_{k,c'}(H').
\]
Then $c(0)=v=c'(0)$, since $q^*\le q$ belongs to both filters. By \ref{E2}, applied to $H=\pi[H']$, we
have $y_{k,c'}(H')=y_{k,c'+\ind_d}(H)$. So $y_{k,c}(H)=y_{k,c'+\ind_d}(H)$, and $c=c'+\ind_d$ by
Lemma~\ref{lem:D}. But $0\in d$, so $c(0)\ne c'(0)$, a contradiction. This proves the first claim, and
the second follows, since $\cD_M\in M$ is a binary family in $M$ and
$\ran(Y_n\res M)\subseteq\ran(Y_n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorems~\ref{thm:spots} and~\ref{thm:SC} the sentence $\varphi$ is provable in $\SPOTS$ and in
$\SPOT+\mathrm{SC}$. Suppose that $\ZF$ proves $\varphi$. Then a finite set $\Gamma$ of axioms of $\ZF$
proves $\varphi$. The construction of $M$ and the proof that $M$ satisfies $\Gamma$ and not $\varphi$ need
only that $W$ satisfies a certain finite part of $\ZFC$, and $\ZFC$ proves that a countable transitive
model $W$ of this finite part exists. So $\ZFC$ proves that there is a model of $\Gamma$ and
$\neg\varphi$, although $\Gamma$ proves $\varphi$. Hence $\ZFC$ is inconsistent, and so
is $\ZF$, by G\"odel's theorem that the consistency of $\ZF$ implies that of $\ZFC$.
\end{proof}

\section{Two remarks}\label{sec:remarks}

\subsection{Ultrafilters over the model}
If dependent choice holds in a model of $\ZF$, then the forcing with infinite subsets of $\omega$, ordered
by inclusion modulo finite sets, adds a nonprincipal ultrafilter on $\omega$ and adds no reals. Over $M$
this is impossible, for this or any other forcing.

\begin{corollary}\label{cor:uf}
Let $N$ be a transitive model of $\ZF$ with $M\subseteq N$, and suppose that in $N$ there is a
nonprincipal ultrafilter on $\omega$. Then $N$ contains a real that is not in $M$. In particular, in $M$
there is no nonprincipal ultrafilter on~$\omega$.
\end{corollary}
\begin{proof}
Suppose that $N$ and $M$ have the same reals. Then $\cD_M$ is a binary family in $N$, since the classes
$\cl z$ and the sets $\{u(x_n,c):c\in2^\omega\}$ are the same in $M$ and in $N$. By
Lemma~\ref{lem:phi-easy}, applied in $N$, there is $z\in N$ with $z(n)\in\ran(Y_n\res M)$ for all $n$. The
set $\{2^n3^m:n<\omega,\ m\in z(n)\}$ is a real of $N$, so it is in $M$, and then $z\in M$. This contradicts
Proposition~\ref{prop:fail}. The second claim is the case $N=M$.
\end{proof}

The corollary does not exclude that an extension of $M$ with more reals contains an ultrafilter on the set
of all reals of $M$, and it is no obstacle to constructing models of $\SPOT^+$: this theory is
conservative over $\ZF$, so it is consistent with every sentence in the language of membership that
holds in $M$.

\subsection{What remains open}
Theorem~\ref{thm:main} leaves the following questions. Is $\SPOTS$ conservative over $\ZF+\ACC$
(see Section~\ref{ss:known})? Can one describe the sentences in the language of membership that are provable
in $\SPOTS$, or in $\SPOT+\mathrm{SC}$? For instance, is $\SPOTS$ conservative over $\ZF+\varphi$?

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}